\documentclass[11pt]{article}
\usepackage[a4paper,left=26mm,right=26mm,top=23mm,bottom=24mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsfonts,mathtools,amsthm}
\usepackage{txfonts}
\usepackage{booktabs,array,enumitem,microtype,mathrsfs,float,needspace}
\usepackage{tikz}
\usepackage{fancyhdr}
\newcommand{\runningtitle}{Matroid representability over all fields}
\usepackage[numbers,sort&compress]{natbib}
\usepackage{url}
\usepackage[hidelinks,hypertexnames=false]{hyperref}
\hypersetup{bookmarksnumbered=true,
  pdfauthor={Yangcheng Li},
  pdftitle={Comparing Rank-Three Matroid Representability over All Fields},
  pdfkeywords={rank-three matroids, representability, undecidability, intrinsic dimension, function fields}}
\ifdefined\pdfglyphtounicode
  \pdfglyphtounicode{nequal}{2260}
  \pdfglyphtounicode{nelement}{2209}
  \pdfglyphtounicode{dashedarrowright}{21E2}
  \pdfglyphtounicode{notlessequal}{2270}
  \pdfglyphtounicode{subsetnoteql}{228A}
  \pdfglyphtounicode{tfm:txsyb/A}{1D538}
  \pdfglyphtounicode{tfm:txsyb/P}{2119}
  \pdfglyphtounicode{tfm:txsyb/Q}{211A}
  \pdfglyphtounicode{tfm:txmia/M}{1D510}
  \pdfglyphtounicode{tfm:txsy/L}{2112}
\fi
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem{example}[theorem]{Example}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\F}{\mathbb F}
\newcommand{\R}{\mathbb R}

\newcommand{\PP}{\mathbb P}
\newcommand{\OO}{\mathcal O}
\newcommand{\HH}{\mathcal H}
\newcommand{\Br}{\operatorname{Br}}
\newcommand{\trdeg}{\operatorname{trdeg}}
\newcommand{\cdim}{\operatorname{cdim}}
\newcommand{\Spec}{\operatorname{Spec}}

\newcommand{\hd}[1]{\par\smallskip\noindent\textit{#1.}\enspace\ignorespaces}
\setlist[enumerate]{label=\textup{(\roman*)},leftmargin=2em,itemsep=2pt,topsep=4pt}
\allowdisplaybreaks[2]
\begin{document}
\title{Comparing Rank-Three Matroid Representability\\over All Fields}
\author{Yangcheng Li\thanks{Email: \texttt{liyc@m.scnu.edu.cn}.}\\[3pt]
\small School of Mathematical Sciences, South China Normal University\\
\small Guangzhou 510631, Guangdong, China}
\date{}
\maketitle
\begin{abstract}
Given two simple rank-three matroids, can one decide whether every field representing the first also represents the second? We prove that inclusion and equality of their classes of representing fields are both complete among computably enumerable problems. This holds even when no line has more than three points and each point lies on at most six three-point lines. In the reduction, the two matroids agree over every field of positive characteristic, every algebraic extension of \(\Q\) and every extension of any completion of \(\Q\). A single genus-two function field, \(\Q(t)(\sqrt{3t^6+21845})\), detects every failure of inclusion in this family. We then ask for the least dimension of a finite-type \(\Q\)-scheme having a \(K\)-point exactly when a given matroid is representable over \(K\), for every \(K/\Q\). We construct examples where this minimum takes either of two prescribed, sufficiently separated positive values according to a halting problem. The proof combines a uniform interpretation of integer arithmetic with a linear-size construction of matroids that controls all collinear triples and all finite fields.
\end{abstract}



\section{Two matroids and their fields of representation}

A representation of a simple rank-three matroid \(M\) over a field \(K\) is a labelled set of distinct points of \(\PP^2(K)\) whose collinear triples are precisely the dependent triples of \(M\). Write \(P_M(K)=1\) if a representation exists, and \(P_M(K)=0\) otherwise. For a class of fields \(\mathcal K\), write \(P_M\le_{\mathcal K}P_N\) if
\[
                    P_M(K)=1\ \Longrightarrow\ P_N(K)=1
                    \qquad(K\in\mathcal K).
\]
An omitted subscript means all fields. Equality means implication in both directions. Throughout, fields are commutative. We ask whether a finite procedure can compare these two classes of fields from the two lists of bases.

Two related problems have positive answers. Representability over \emph{some} field is decidable \cite{Vamos}. Translate the minors into polynomial equations over \(\Z\), using inverses for nonvanishing. Search in parallel for a proof that the coordinate ring is zero and for a point over a finite field. One search must succeed, since a nonempty scheme of finite type over \(\Z\) has a closed point with finite residue field. Comparison over \emph{all finite fields} is decidable by Ax's theorem \cite{Ax140}, applied to the sentence comparing the two systems of minors. Comparison over all fields behaves differently, even if no possible counterexample has positive characteristic.

\subsection{Main results}
By a line we mean a rank-two flat of the matroid. Our constructions satisfy the two bounds
\begin{equation}\label{eq:sparse}
   |\ell|\le3\quad\text{for every line }\ell,\qquad
   \#\{\ell:x\in\ell,\ |\ell|=3\}\le6\quad\text{for every element }x .
\end{equation}
For simple rank-three matroids the first bound is the sparse paving condition. Equivalently, two distinct dependent triples share at most one element. A smaller bound of two would force uniformity, so for a fixed number of elements there would be only one matroid to consider.

A set is computably enumerable (c.e.) if some machine halts exactly on its members. Completeness is for computable many-one reductions. Fix a c.e.-complete halting set \(\HH\) on positive integers. In statements with a promise, the reduction always produces inputs satisfying the promise. The upper bounds hold without the additional arithmetic promises.

Put
\begin{equation}\label{eq:objects}
 B:\ X^2-3Y^2=5Z^2,\qquad
 F=\Q(t)\big(\sqrt{3t^6+21845}\big).
\end{equation}
Here \(B\) is a projective conic with homogeneous coordinates \([X:Y:Z]\). For a scheme \(X\) we use \(P_X(K)=[X(K)\ne\varnothing]\) over extensions of its base field. A number field is a finite extension of \(\Q\).

\begin{theorem}[Comparison over fields]\label{thm:main}
Implication and equality of representation predicates of simple rank-three matroids are c.e.-complete, both over all fields and over all fields of characteristic zero. There is a computable sequence of pairs \(M_e,N_e\), satisfying \eqref{eq:sparse}, such that \(P_{N_e}\le P_{M_e}\) and the following assertions hold.
\begin{enumerate}
\item In positive characteristic both answers are \([\,|K|>b_e\,]\) for a common computable integer \(b_e\).
\item On all algebraic extensions of \(\Q\), and on all extensions of every completion of \(\Q\), both answers equal \(P_B\).
\item The field \(F\) in \eqref{eq:objects} represents \(M_e\) for every \(e\), and
\begin{equation}\label{eq:equiv}
 e\in\HH\ \Longleftrightarrow\ P_{M_e}\le P_{N_e}
 \ \Longleftrightarrow\ P_{M_e}=P_{N_e}
 \ \Longleftrightarrow\ P_{N_e}(F)=1 .
\end{equation}
\end{enumerate}
Thus representability over \(F\) is c.e.-complete. Every failure in the reduction has least distinguishing transcendence degree one over \(\Q\). When comparison is restricted to characteristic zero, the reduction can even keep the left matroid fixed. All assertions admit a second construction replacing \(t^6\) in \(F\) by \(t^{10}\).
\end{theorem}

In the all-field statement the cutoff can vary with the pair. A fixed successful finite field of size \(q\) would bound the size of every simple rank-three input it represents by \(q^2+q+1\).

For a nonempty characteristic-zero predicate \(P\) of a finite-type \(\Q\)-scheme put
\begin{equation}\label{eq:dim}
 d(P)=\min\{\dim X:X\text{ of finite type over }\Q,\ 
                P_X(K)=P(K)\text{ for every }K/\Q\}.
\end{equation}
Write \(d(M)=d(P_M|_{\operatorname{char}0})\). This minimum concerns the existence of a point. A realization space itself may have many parameters that the predicate does not need. For example, every uniform rank-three matroid is representable over every infinite field, so its minimum is zero. In general, fixing a basis as the three coordinate points and taking affine charts for the other points gives
\(d(M)\le 2(|M|-3)\) whenever \(d(M)\) is defined.

\begin{theorem}[Two exact dimensions]\label{thm:gap}
There is a constant \(h\ge1\) such that for \(a\ge1\), \(d\ge a+h\) and \(e\ge1\) one can compute a pair of simple rank-three matroids \(M,N\) of size \(O(d+\log(e+1))\) each, satisfying \eqref{eq:sparse} and
\[
 d(M)=a,\qquad
 d(N)=\begin{cases} a & e\in\HH,\\ d & e\notin\HH.\end{cases}
\]
One has \(P_N\le P_M\), with equality over all fields exactly for \(e\in\HH\). The pair satisfies the agreement assertions \textup{(i)} and \textup{(ii)} of Theorem~\ref{thm:main}, with the cutoff now allowed to depend on all three inputs.
\end{theorem}

\begin{corollary}\label{cor:threshold}
For every fixed integer \(a\ge1\), the test \(d(M)\le a\) is c.e.-complete on simple rank-three matroids representable over some characteristic-zero field. For some absolute \(c>0\), no algorithm distinguishes \(d(M)=1\) from \(d(M)\ge c|M|\) under the promise of these two disjoint alternatives at sufficiently large size. Both assertions hold with the fixed number-field predicate \(P_B\) and the bounds \eqref{eq:sparse}.
\end{corollary}

\subsection{What the comparison adds}
The distinction between an arbitrary comparison and one satisfying the agreement conditions is essential. A matroid is representable over every characteristic-zero field exactly when it is representable over \(\Q\). Thus comparison with the left matroid \(U_{3,3}\) already contains the rational representability problem. Sturmfels \cite{Sturmfels} relates that problem to rational Diophantine solvability. In rank three, the universality theorem in Cartwright \cite[Theorem~5.3]{Cartwright} transfers the existence of points over any infinite field. Indeed, a nonempty open subset of an affine space over such a field has a rational point.

Consequently the Diophantine definition in Bhargava--Burungale \cite[Theorem~A]{BB}, combined with universality, already yields hardness of unrestricted characteristic-zero comparison. This route can separate the two predicates at \(\Q\) itself. Also, the parameter-free constant-field result stated by Jaswal and Ryan \cite[Theorem~1.1]{JR} would allow one to restrict variables in \(F\) to \(\Q\), since \(F\) is regular over \(\Q\). Together with \cite{BB} this gives another route to hardness over \(F\) alone. Our proof uses neither of these recent preprints. We need an equation over \(\Q\) that works over \(F\), retains its negative instances over products of conics, and fits into a comparison invisible over \emph{every} algebraic extension and every extension of a completion.

Several related problems use different comparison data. Characteristic sets \cite{CV} keep only the characteristics for which some representation exists. Both matroids in Theorem~\ref{thm:main} have the same characteristic set. Baker and Lorscheid \cite[Definition~6.16 and Theorem~6.20]{BL} compare matroids by their representing pastures and classify these classes for matroids without large uniform minors. A bound on line size in a matroid need not persist under contraction. K\"uhne, Pendavingh and Yashfe \cite{KPY} treat skew-linear and multilinear representations.

There is also a distinction between specifying incidences on a list of lines and specifying every collinear triple. Roy \cite[Theorem~9]{Roy} and Ganz \cite[Section~8]{Ganz} give sparse incidence constructions over infinite fields. Their feasibility conditions control membership on the named lines. Here the line bound applies to the entire matroid, so the construction must exclude all unintended collinear triples. It must also give the two inputs exactly the same behavior on small finite fields.

\subsection{Plan of the proof}
We first build two schemes. A conic supplies the common answer on the prescribed families of fields. A curve supplies the extra point over \(F\), and an integer interpretation decides whether the second scheme also has such a point. Sections~\ref{sec:curve} and~\ref{sec:integers} give the arithmetic, using the elliptic-curve method of Denef \cite{Denef} and Moret-Bailly \cite{MB140}. Sections~\ref{sec:compare} and~\ref{sec:dimension} deduce the comparison and the dimension bounds from a transfer statement.

The transfer has two parts. Section~\ref{sec:rows} gives the three-point lines and a quadratic bound above which every solution lifts. This suffices for the characteristic-zero results. Sections~\ref{sec:cutoff}--\ref{sec:last} handle all smaller fields by adding the same short test for field size to each input.

\section{A curve with a prescribed failure of descent}\label{sec:curve}

We need \(C(K)\ne\varnothing\) to imply \(B(K)\ne\varnothing\) on the fields of Theorem~\ref{thm:main}\textup{(ii)}, while \(B\) has no point over \(\Q(C)\). We arrange this using an odd-degree map to a second conic.

For the rest of the arithmetic argument fix \(g=2\) or \(4\). Put
\[
 h_g(t)=3t^{2g+2}+21845,\qquad C:\ y^2=h_g(t),\qquad F=\Q(C),
\]
where the curve means its smooth projective model. Let \(A\) be the conic
\(X^2-3Y^2=21845Z^2\). We identify a conic with its quaternion class when working in a Brauer group, writing \([A]\) for the class of \(A\).

\begin{lemma}\label{lem:curve}
The curve \(C\) is geometrically integral of genus \(g\), has real points, and has no rational point. A point of \(C\) forces a point of \(B\) over any algebraic extension of \(\Q\) and over any extension of any completion of \(\Q\). Nevertheless
\[
 \ker\big(\Br(\Q)[2]\longrightarrow\Br(F)[2]\big)
       =\langle[A]\rangle,\qquad B(F)=\varnothing .
\]
\end{lemma}
\begin{proof}
The double cover of the line has \(2g+2\) simple geometric branch points, giving the genus and geometric integrality. At infinity the two points are real. The map
\[
                 (t,y)\longmapsto [y:t^{g+1}:1]
\]
extends to \(C\to A\) and has odd degree \(g+1\). Indeed, at either geometric simple zero of \(Y/Z\) on \(A\), adjoining a \((g+1)\)-st root is totally ramified.

We use the local invariant sequence for the Brauer group of a number field and its restriction formula \cite{Neukirch,GilleSzamuely}. The ramification sets of \(A\) and \(B\) are respectively
\[
                   \{3,5,17,257\},\qquad \{3,5\}.
\]
In fact \(21845=5\cdot17\cdot257\). Each of these three primes is \(5\bmod 12\), so \(3\) is a nonsquare there. At \(3\) the second entries of both quaternion symbols are nonsquare units. All remaining odd primes and the real place split both symbols, and reciprocity accounts for \(2\). In particular \(A(\Q)=\varnothing\).

At each completion, the class of \(B\) is zero or equals that of \(A\). This persists under arbitrary extensions of the completion. Applying the local-global principle over a number field gives the implication there, and a point over an algebraic extension descends to a number field. Finally the kernel over \(\Q(A)\) is generated by \([A]\) by Amitsur's theorem \cite[Theorem~5.4.1]{GilleSzamuely}. The subsequent odd-degree extension is injective on two-torsion by corestriction. The two ramification sets show that \([B]\notin\langle[A]\rangle\).
\end{proof}

\subsection{A finite calculation at the prime seven}
Set \(f(t)=t^3+t+1\). We use the elliptic curve \(E:Y^2=f(X)\) and the smooth projective curve \(D:y^2=h_g(t)f(t)\).

\begin{lemma}\label{lem:cartier}
Every \(\Q\)-morphism from \(C\) or \(D\) to \(E\) is constant.
\end{lemma}
\begin{proof}
All curves in question have good reduction at \(7\). For a check, the table gives the polynomial discriminant modulo \(7\) as well as the matrix test below. A morphism to \(E\) extends over the smooth proper source model over \(\Z_7\) by the N\'eron mapping property of the abelian scheme \cite{BLR184dep}. If nonconstant, it stays nonconstant because the pullback of the origin divisor's line bundle has constant positive degree in the family. Over \(\F_7\), factoring out powers of the source Frobenius therefore gives a nonconstant separable map to the same elliptic curve. Its pullback on regular differentials is injective and commutes with Cartier.

For \(y^2=H(t)\) of genus \(r\) in the table, the matrix on the basis \(t^{j-1}dt/y\), with images in columns, is
\begin{equation}\label{eq:cartier}
 U(H)_{ij}=[t^{7i-j}]\,H(t)^3,\qquad 1\le i,j\le r .
\end{equation}
Indeed \(1/y=H^3/y^7\), and Cartier keeps the terms of degree \(7i-1\) multiplying \(dt\), sending \(t^{7i-1}dt\) to \(t^{i-1}dt\) \cite{AH}. The coefficient field is the prime field. Thus a separable map would give the eigenvalue \(3\) of \(U(f)=(3)\) on the source.
\begin{center}
\begin{tabular}{@{}lrrr@{}}
\toprule
\(H\)&\(r\)&\(\operatorname{disc}(H)\bmod 7\)&\(\det(3I-U(H))\bmod 7\)\\
\midrule
\(f\)&1&4&0\\
\(h_2\)&2&6&2\\
\(h_2 f\)&4&5&6\\
\(h_4\)&4&3&4\\
\(h_4 f\)&6&6&2\\
\bottomrule
\end{tabular}
\end{center}
For example \(h_2\equiv 3t^6+5\) gives \(U(h_2)=\operatorname{diag}(1,2)\). For the two products the matrices from \eqref{eq:cartier} are respectively
\[
 \begin{pmatrix}5&4&1&3\\2&5&3&6\\4&3&5&6\\6&0&4&4\end{pmatrix},
 \qquad
 \begin{pmatrix}4&4&1&3&4&4\\4&3&3&1&6&0\\2&1&0&3&3&3\\
 6&6&6&5&1&6\\1&3&4&4&6&2\\0&0&6&0&4&4\end{pmatrix}.
\]
The four nonzero determinants rule out the required eigenvalue.
\end{proof}

\section{Integer arithmetic without naming a function}\label{sec:integers}

Let \(Z\) be a product of smooth conics over \(\Q\) with real points, allowing \(Z=\Spec\Q\), and put \(L=F(Z)\). We first interpret the integers with parameters in \(F\). We then remove them. The uniformity in \(Z\) will be used for the dimension lower bound.

\subsection{Two groups of points}
Let \(\mathcal E\) be the twist over \(\Q(t)\) given by
\[
               f(t)Y^2=f(X),\qquad \gamma=(t,1).
\]
We write \(O\) for the origin of either elliptic curve.

\begin{lemma}\label{lem:groups}
For every such \(Z\),
\[
   E(L)=E(F)=E(\Q),\qquad
   \mathcal E(L)=\mathcal E(F)=\mathcal E(\Q(t))=\Z\gamma .
\]
The affine \(X\)-coordinates in \(E(\Q)\) are unbounded above in \(\R\).
\end{lemma}
\begin{proof}
Passing from \(F\) to \(L\) adds no points of either elliptic curve. Over an algebraic closure the product is rational, and a rational map from projective space to an elliptic curve is constant by restriction to lines. Geometric integrality gives descent of the constant point. The equality for \(E(F)\) follows from Lemma~\ref{lem:cartier}, since rational maps from smooth projective curves to proper varieties extend.

Over \(\Q(t)\), untwisting identifies points of \(\mathcal E\) with rational maps \(E\to E\) that commute with negation. Any such morphism is an endomorphism followed by translation by a rational two-torsion point \cite{Silverman141}. There is no nonzero rational two-torsion since \(f\) has no rational root. Moreover \(\operatorname{End}_{\Q}(E)=\Z\) since an endomorphism acts on a rational differential by a rational scalar preserving the complex period lattice, and hence by an integer. The identity corresponds to \(\gamma\).

Let \(\sigma\) be the involution of \(F/\Q(t)\). For \(P\in\mathcal E(F)\), the point \(\sigma P-P\) is anti-invariant. An affine anti-invariant point has \(X\in\Q(t)\) and \(Y=\sqrt{h_g(t)}\,Y_0\) with \(Y_0\in\Q(t)\). It would give a map
\[
            D\longrightarrow E,\qquad (t,y)\longmapsto
                    (X(t),yY_0(t)).
\]
The map is constant by Lemma~\ref{lem:cartier}, and its value would be a rational affine two-torsion point. Thus \(\sigma P-P=O\).

Finally the double of \((0,1)\in E(\Q)\) is \((1/4,-9/8)\), so the Nagell--Lutz theorem gives infinite order. In the compact group \(E(\R)\), differences of distinct multiples tend to the origin along a sequence. Their \(X\)-coordinates tend to \(+\infty\).
\end{proof}

\subsection{Reading integers at infinity}
The following specialization argument uses Denef's description of multiplication and the real-place test of Moret-Bailly \cite{Denef,MB140}. Write \(s=1/t\) and \(\OO=\Q[s]_{(s)}\). Define
\[
             u(O)=0,\qquad u(X,Y)=\frac{X}{tY}.
\]
An affine point in Lemma~\ref{lem:groups} cannot have \(Y=0\), since the twist has no nonzero point of order two. For every integer \(n\),
\begin{equation}\label{eq:special}
             u([n]\gamma)\in\OO,\qquad u([n]\gamma)(0)=n .
\end{equation}
Indeed, for \(n\ne0\) untwist over the function field of \(E\). With \(P_0=(t,\sqrt{f(t)})\) and local parameter \(v=-X/Y\) on \(E\) at \(O\), the function is
\(v([n]P_0)/v(P_0)\). Its leading value is \(n\) by the formal group law. The ratio belongs to \(\Q(t)\), so regularity and this value descend to \(s=0\).

\begin{lemma}\label{lem:reading}
There is one existential interpretation of \((\Z,0,1,+,\cdot)\) with parameters in \(F\) which gives exactly this ring over every \(L=F(Z)\) above.
\end{lemma}
\begin{proof}
Use the entire group \(\mathcal E(L)\) as the domain, with \(O,\gamma\) and the group law. For \(x\in\OO\) the test
\begin{equation}\label{eq:five}
 \exists\,a,b,w_1,\ldots,w_5\in L:\quad
       b^2=f(a),\qquad (a-t)x^2+2=\sum_{i=1}^5 w_i^2
\end{equation}
holds precisely when \(x(0)=0\). For necessity, order \(L\) with \(s\) positive infinitesimal. Such an ordering exists by taking a real point above infinity and a real point on each conic. In the completed local ring of the real product, \(s\) is one member of a regular parameter system. Embed the fraction field in iterated Laurent series over \(\R\) with positive infinitesimal parameters. By Lemma~\ref{lem:groups}, \(a\) is rational. If \(x(0)\ne0\) the left side of the second equality in \eqref{eq:five} is negative.

Conversely, if \(x(0)=0\), write \(x=P(t)/Q(t)\) in lowest terms. Then \(t x^2\to0\) as \(|t|\to\infty\). By Lemma~\ref{lem:groups} choose \(a\) larger than every real root of \(Q\), positive and large enough that \(t x^2<1\) for all \(t>a\). The polynomial
\[
                       (a-t)P(t)^2+2Q(t)^2
\]
is strictly positive. For \(t<a\) use coprimality, at \(a\) use \(Q(a)\ne0\), and for \(t>a\) divide by \(Q(t)^2\) and use the bound on \(t x^2\). By Pourchet's five-squares theorem \cite{Pourchet143} it is \(\sum_{i=1}^5 P_i(t)^2\) with \(P_i\in\Q[t]\). Take \(w_i=P_i/Q\).

Apply \eqref{eq:five} only to the elements
\(x=u(P_3)-u(P_1)u(P_2)\) of \(\OO\). By \eqref{eq:special} this expresses integer multiplication. There is no need to define \(\OO\) in \(L\). The affine charts of the group law, the origin case and the nonvanishing tests are finite existential conditions.
\end{proof}

\subsection{Passing to rational coefficients}
\begin{proposition}\label{prop:program}
There are computable finite-type \(\Q\)-schemes \(W_e\to C\) of uniformly bounded dimension, whose point predicates have existential arithmetic descriptions of size \(O(1+\log(e+1))\), with
\[
 e\in\HH\ \Longrightarrow\ W_e(F)\ne\varnothing,\qquad
 e\notin\HH\ \Longrightarrow\ W_e(F(Z))=\varnothing
                         \quad\text{for every such }Z .
\]
\end{proposition}
\begin{proof}
By the Davis--Putnam--Robinson--Matiyasevich theorem, use a fixed Diophantine equation for \(\HH\) over the integers \cite{Jones140}. Nonnegativity, if needed, is expressed by four squares. Translate the equation by Lemma~\ref{lem:reading}, using \([e]\gamma\) for the input. The latter is computed by binary doubling and addition with \(O(1+\log(e+1))\) operations. This is the only variable-length part. We count shared arithmetic gates before polynomial expansion.

Evaluate the coefficients in \(F\) at a variable point of an affine open of \(C\). At each step in computing \([e]\gamma\), choose a single affine formula valid at the generic point, by exact arithmetic in \(F\). Require its denominators to be invertible. These finitely many restrictions still leave a nonempty open. Keep intermediate outputs as graph variables and impose \(dv=1\) for each inverted denominator \(d\). Every such variable is unique over this open. Thus the graph has the same dimension as the open, however long the computation. The remaining variables belong to a fixed formula, with a fixed finite disjoint union for its alternatives. This produces \(W_e\to C\) with a uniform dimension bound. The only variable-length part uses a bounded number of gates per input bit.

For \(e\in\HH\) use the generic point of \(C\). For the converse, put \(L=F(Z)\) and suppose that \(W_e(L)\ne\varnothing\). The image on \(C\) cannot be closed since \(\Q\) is algebraically closed in \(L\) and \(C(\Q)=\varnothing\). A generic image defines an embedding \(F\hookrightarrow L\). Any such embedding has image exactly the distinguished \(F\). Indeed the corresponding rational map \(Z_F\dashrightarrow C_F\) is constant after passing to an algebraic closure of \(F\), by rationality of the source and positive genus of the target. It descends to an \(F\)-point. The resulting nonconstant self-map of \(C\) is an automorphism by Riemann--Hurwitz, since \(g\ge2\).

Every \(\Q\)-automorphism of \(F\) extends to \(F(Z)\) by acting trivially on the second factor. Applying its inverse transports the putative solution to the original embedding. Lemma~\ref{lem:reading} now gives \(e\in\HH\).
\end{proof}

\section{Comparing two representation predicates}\label{sec:compare}

We give the precise form of the transfer used below. An arithmetic system consists of existentially quantified scalar inputs, \(+,-,\times\) gates with constants \(0,1\), and equality and inequality tests on their outputs. Here an inequality means \(\ne\). Its size is one plus the total number of inputs, gates and tests. For instance \(u\ne v\) is equivalent to the existence of \(w\) with \((u-v)w=1\). A disjunction of a bounded number of systems has linear cost. Use idempotent selectors, require exactly one active branch by pairwise orthogonality and sum one, and multiply each output equation by the selector for its branch. Over a field this also works in characteristic two.

\begin{proposition}[Simultaneous transfer]\label{prop:transfer}
Given a finite list of systems of size at most \(s\), one can compute an integer \(b\) with \(s^2\le b\le c_0s^2\) and a simple rank-three matroid \(M_{\mathcal S}\) on at most \(c_1s\) points for each listed system \(\mathcal S\), with
\begin{equation}\label{eq:transfer}
 P_{M_{\mathcal S}}(K)=1
 \quad\Longleftrightarrow\quad
 |K|>b\ \text{ and }\ \mathcal S\text{ has a solution in }K
\end{equation}
over every field. Every output satisfies \eqref{eq:sparse}. The constants are absolute. One may supply a larger size bound \(s\) than the actual sizes.
\end{proposition}

The proof occupies Sections~\ref{sec:rows}--\ref{sec:last}. The size estimate concerns the number of elements. We make no polynomial-time assertion for the search that synchronizes the cutoff.

\begin{proof}[Proof of Theorem~\ref{thm:main}]
At the scheme level take disjoint unions
\[
                  X=B\sqcup C,\qquad Y_e=B\sqcup W_e .
\]
The map \(W_e\to C\) gives \(P_{Y_e}\le P_X\). By Lemma~\ref{lem:curve}, both predicates give the answer \(P_B\) on the fields specified in part~\textup{(ii)}.

Suppose \(e\in\HH\). Given a point of \(C\) over \(K/\Q\), consider its image as a scheme point. If closed, its residue field is a number field embedded in \(K\), so \(B(K)\ne\varnothing\). If generic, its residue field is \(F\) and the point of \(W_e\) from Proposition~\ref{prop:program} extends to \(K\). This proves equality. For \(e\notin\HH\), \(F\) separates \(X\) from \(Y_e\) by Lemma~\ref{lem:curve} and Proposition~\ref{prop:program} with \(Z=\Spec\Q\).

Use integral systems for these two presentations, keeping the equation for \(B\) in \eqref{eq:objects} as a common alternative. A nonzero vector of coordinates \((x_i)\) can be required by \(\sum w_ix_i=1\) with new variables \(w_i\). Clear the other rational coefficients using the fixed charts and inverse tests. Over every prime field the homogeneous ternary quadratic for \(B\) has a nontrivial zero by Chevalley--Warning, including at bad reduction. Thus both systems hold over every field of positive characteristic. Proposition~\ref{prop:transfer} gives the desired pair with its common cutoff. The transcendence degree claim follows from agreement over algebraic extensions and the witness \(F\). For characteristic-zero comparison alone apply the transfer to \(X\) once and retain the resulting left matroid for all \(e\).

For the upper bounds, representability is existential in the language of rings by the vanishing and nonvanishing of the \(3\)-rowed minors of a matrix. Enumerate formal proofs of implication or equivalence from the field axioms, adding the recursive characteristic-zero axioms if required. First-order completeness gives termination on all affirmative inputs. Over the single field \(F\), enumerate matrices using its computable field operations and test their minors directly. The reductions just proved give the matching lower bounds.
\end{proof}

\begin{remark}
Both predicates hold over \(\Q(B)\) but fail over \(\Q\). A zero-dimensional finite-type \(\Q\)-scheme with a \(\Q(B)\)-point has a rational point, since its residue field at the image is finite over \(\Q\) and \(\Q\) is algebraically closed in \(\Q(B)\). Thus \(d(M_e)=1\), using the presentation \(B\sqcup C\), and \(d(N_e)\ge1\). We next force larger exact values by adjoining independent conics.
\end{remark}

\section{Two prescribed minimum dimensions}\label{sec:dimension}

The comparison uses one curve to force a single transcendental parameter. To force further parameters we use conics whose classes stay independent over the function field of that curve.

\begin{lemma}\label{lem:conics}
For \(i\ge1\) put \(u_i=2^{2^{i+3}}+1\), let \(V_i\) be the conic \(X^2-3Y^2=u_i Z^2\), and put
\[
    Z_j=V_1\times\cdots\times V_j,\qquad
    Z_0=\Spec\Q,\qquad L_j=F(Z_j).
\]
Every \(V_i\) has real points. The classes of \(B,V_1,\ldots,V_j\) are independent in \(\Br(F)[2]\). Furthermore
\[
       B(L_j)=\varnothing,\qquad \cdim((Z_j)_F)=j .
\]
Here canonical dimension is the least dimension of the image closure of a rational self-map. The products have arithmetic descriptions of size \(O(1+j)\).
\end{lemma}
\begin{proof}
The Fermat numbers are pairwise coprime by the identity
\(\prod_{k=0}^{m-1}(2^{2^k}+1)=2^{2^m}-1\). The first three with \(k\ge1\) are \(5,17,257\). Each \(u_i\) is \(5\bmod 12\), so the Jacobi symbol \((3/u_i)\) equals \(-1\). Some prime divisor \(\ell_i\) occurs to odd exponent with \(3\) a nonsquare modulo \(\ell_i\). The extension adjoining \(\sqrt3\) there is unramified quadratic. Its norms include all units and have even valuation. Thus \([V_i]\) is nonzero locally while \([A],[B]\) and the other conic classes vanish there. Together with Lemma~\ref{lem:curve} this gives the asserted independence. Real solubility follows from \(u_i>0\), and repeated squaring constructs every required constant with a linear total number of gates.

Successive application of Amitsur's theorem gives
\[
      \ker(\Br(F)\to\Br(L_j))=\langle[V_1],\ldots,[V_j]\rangle .
\]
Indeed one subtracts a multiple of the last class and proceeds by induction. In particular \([B]\) survives. The displayed generators have index two and hence form a minimal basis in the sense of Karpenko--Merkurjev, since every nonzero class in this subgroup has index at least two. By Karpenko and Merkurjev \cite[Corollaries~2.7 and~2.8]{KarpenkoMerkurjev} every rational self-map of the product of the corresponding Severi--Brauer varieties is dominant. Its canonical dimension is therefore \(\sum_{i=1}^j(2-1)=j\). For \(j=0\) the assertion is immediate.
\end{proof}

\begin{lemma}\label{lem:lower}
Suppose \(P(L_j)=1\) and, for every \(\Q\subseteq K\subseteq L_j\),
\[
            P(K)=1\ \Longrightarrow\ C(K)\ne\varnothing
                         \text{ and }Z_j(K)\ne\varnothing .
\]
Then \(d(P)\ge j+1\).
\end{lemma}
\begin{proof}
Take an \(L_j\)-point of a presentation \(T\) and let \(K\subseteq L_j\) be the residue field of its image. The given point over \(K\) implies \(P(K)=1\). By the argument on embeddings in Proposition~\ref{prop:program}, a \(K\)-point of \(C\) forces the distinguished copy of \(F\) to lie in \(K\). The \(K\)-point of \(Z_j\), evaluated over \(L_j\), gives a rational self-map of \((Z_j)_F\) with image dimension at most \(\trdeg_F K\). Hence
\(\dim T\ge\trdeg_\Q K=1+\trdeg_F K\ge1+j\)
by Lemma~\ref{lem:conics}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:gap}]
Take an integer \(h\ge1\) bounding the dimensions of the schemes \(W_e\). Use
\begin{align*}
 X_a &= B\sqcup(C\times Z_{a-1}),\\
 Y_{e,a,d} &= B\sqcup(C\times Z_{d-1})\sqcup(W_e\times Z_{a-1}).
\end{align*}
The dimensions of these particular presentations are \(a,d\) because \(h+a-1\le d\). Projection and \(W_e\to C\) give \(P_Y\le P_X\). Both predicates equal \(P_B\) over the fields of Theorem~\ref{thm:main}\textup{(ii)}. At \(L_{a-1}\) the second component of \(X_a\) has a point and \(B\) does not. This exclusion persists over every subfield, giving \(d(P_X)=a\) by Lemma~\ref{lem:lower}.

For \(e\in\HH\), retain the given \(Z_{a-1}\)-point in the generic case of the proof of Theorem~\ref{thm:main}. The closed case already gives a point of \(B\). Thus \(P_Y=P_X\). For \(e\notin\HH\), at \(L_{d-1}\) the middle component of \(Y\) has a point. Its first and last components have none by Lemma~\ref{lem:conics} and Proposition~\ref{prop:program}. Neither can have a point over a subfield. Lemma~\ref{lem:lower} with \(j=d-1\) now gives \(d(P_Y)=d\), also proving inequality of the predicates.

Use the same common quadratic alternative in positive characteristic as before. The descriptions have size \(O(d+\log(e+1))\) by Lemma~\ref{lem:conics} and Proposition~\ref{prop:program}. Apply Proposition~\ref{prop:transfer}. The auxiliary variables used for arithmetic descriptions do not enter the dimension upper bounds, which come from the original schemes.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:threshold}]
Enumerate finite lists of affine \(\Q\)-schemes of dimension at most \(a\), using Gr\"obner bases to test dimension. Dovetail proofs over characteristic-zero fields that the disjunction of a list gives the input predicate. The domain condition itself is decidable by checking existence over \(\overline{\Q}\) via elimination. Finite affine covers suffice. For hardness take \(d=a+h\) in Theorem~\ref{thm:gap}.

For the linear gap choose \(a=1\) and \(d=h+2+\lceil\log_2(e+1)\rceil\). We have \(|N|\le C d\) with \(C\) fixed. Use \(s\ge d\) in the transfer so that the least successful finite-field size tends to infinity. This forces \(|N|\to\infty\), since only finitely many matroids up to isomorphism have bounded size. Taking \(c=1/C\) now gives disjoint alternatives for all sufficiently large inputs. Discarding a finite initial segment cannot make \(\HH\) decidable.
\end{proof}

\section{Encoding arithmetic with three-point lines}\label{sec:rows}

A projective coordinate on a line usually uses four marked points. We label only three. The fourth point will be the common intersection of many lines, forced by collinearities elsewhere in the configuration. The distinction matters because a matroid records \emph{all} collinear triples of its labels.

\begin{proposition}[Transfer with a computable lifting bound]\label{thm:rows136}
From an arithmetic system \(\mathcal S\) of size \(s\) one can construct a simple rank-three matroid \(M\) with \(O(s)\) elements and compute \(L=O(s^2)\) such that
\[
  P_M(K)=1\ \Longrightarrow\ \mathcal S(K)\ne\varnothing,\qquad
  |K|>L\ \Longrightarrow\
  \big(P_M(K)=1\ \Longleftrightarrow\ \mathcal S(K)\ne\varnothing\big).
\]
In the second assertion every solution lifts. Each line contains at most three elements, and each element belongs to at most six three-point lines.
\end{proposition}

\subsection{Arithmetic away from zero and one}
For a field \(K\) write \(K^\circ=K\setminus\{0,1\}\). We first express our conditions using variables in \(K^\circ\) and only the relations
\begin{equation}\label{eq:operations}
      y=x,\qquad y=1-x,\qquad y=1/x,\qquad xyz=1.
\end{equation}
A product \(xy=w\) uses a fresh variable \(z=1/w\) and the last relation. Distinct occurrences may take the same value.

\begin{lemma}\label{lem:shift}
There is a system of the form \eqref{eq:operations} with \(n=O(s)\) variables and \(O(s)\) relations which decodes to \(\mathcal S\) over every field. Every solution of \(\mathcal S\) lifts if \(|K|>9n\).
\end{lemma}
\begin{proof}
Use a scalar \(y_i\) for each wire, with \(y_0,y_1\) reserved for the constants. Replace inequations by inverse equations and subtraction by addition. Following the monic shift in \cite[Section~5]{Cartwright}, put \(T=t\) and \(X_i=t+y_i\). Impose \(X_0=T\), \(X_1=T+1\) for the constant wires and impose \(X_i=X_j\) for each test \(y_i=y_j\). For \(y_i+y_j=y_l\) and \(y_i y_j=y_l\), respectively, impose
\begin{align*}
 T^2+X_i+X_j&=T^2+X_l+T,\\
 T^3+X_iX_j+T^2+T&=T^3+TX_i+TX_j+X_l .
\end{align*}
Subtracting the right side gives exactly the required difference. Evaluate sums from left to right. For a fixed solution, every wire value in these shifted expressions, including each partial sum, is monic in \(t\) of positive degree at most three, in every characteristic. In each addition \(u+v\) the first term has strictly higher degree than the second.

We use the quotient identity for addition as in \cite[Section~8.2]{Ganz}. Require \(uq=v\), except that for the increment \(u+1\) we impose \(q=1/u\) directly. Form
\[
          r=1-q,\qquad w=1-1/r,\qquad
          b=rw=-q,\qquad z=u(1-b)=u+v.
\]
These use only \eqref{eq:operations}. The literal \(1\) requires no variable. Decoding recovers the original wires as \(X_i-T\).

For the lift, \(q=v/u\) is nonconstant by the strict degree inequality. The values \(q,r,1/r,w,b,1-b\) and their reciprocals are nonconstant ratios of polynomials of degrees at most three. Indeed their numerators and denominators can be taken, up to sign, from \(u,v,u-v,u+v\), with \(v=1\) in an increment. At the next operation use the original polynomial for \(z=u+v\). Thus each variable has a value \(P/Q\) with \(P,Q,P-Q\) nonzero polynomials of degrees at most three. Avoiding their roots for all variables excludes at most \(9n\) values of \(t\). The number of new variables and relations per gate is bounded.
\end{proof}

\subsection{Rows and projection centers}
A \emph{row} \(i\) consists of three distinct collinear labels \(O_i,I_i,A_i\). The desired coordinates are \(0,1,a_i\), respectively. Rows have disjoint label sets. We use a simple graph on the rows. Each edge has one new label, its \emph{center}. A match between marks on its two rows prescribes that the two marks and the center form a three-point line.

\hd{Copies and unary relations} For the first three relations of \eqref{eq:operations}, match the entries of the two lists in the indicated order.
\[
\begin{array}{c|c|c}
 \text{relation}&\text{row }i&\text{row }j\\ \hline
 a_j=a_i     &(O_i,I_i,A_i)&(O_j,I_j,A_j)\\
 a_j=1-a_i   &(O_i,I_i,A_i)&(I_j,O_j,A_j)\\
 a_j=1/a_i   &(O_i,I_i,A_i)&(O_j,A_j,I_j)
\end{array}
\]
For a product relation use three new rows in a cycle. On every directed edge \(i\to j\) of this triangle match just \(O_i\) with \(O_j\) and \(I_i\) with \(A_j\). Declare the three centers of the triangle collinear.

\hd{Keeping the triangles separate} Allocate a distinct copy row for each occurrence of a variable, with one row also for any unused variable. For each variable join its copies in a path of equalities. Impose each unary relation, including an equality test, on its two private copies. Subdivide every path edge and every unary edge once, with a different intermediate row each time, using an equality followed by the required relation. This works even when the two ends are copies of the same variable. Attach each row of a product triangle to its own occurrence row by one direct equality edge. At this stage the only triangles are the product triangles, since the subdivided part is bipartite and no two vertices of a product triangle have a common outside neighbor. The maximum degree so far is three.

\hd{Forcing a common intersection} Call the rows just constructed \(R_1,\ldots,R_r\), retaining a free shift row if needed so that \(r\ge1\). Add \(2r\) auxiliary rows \(D_1,\ldots,D_{2r}\). Join \(D_i,D_j\) when \(1\le|i-j|\le2\), and join \(R_k\) to \(D_{2k-1},D_{2k}\). On these new edges match only the two pairs \(O_i,O_j\) and \(I_i,I_j\), using the row names as indices. Declare the three centers of every new triangle collinear. These triangles are precisely
\[
 (D_i,D_{i+1},D_{i+2})\quad\text{and}\quad (R_k,D_{2k-1},D_{2k}).
\]
Different \(R_k\) have disjoint auxiliary neighbors. Figure~\ref{fig:rows} shows both kinds of triangles.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[font=\small,thick,
   orig/.style={circle,draw=black,fill=white,inner sep=0pt,minimum size=6.6mm},
   aux/.style={rectangle,draw=black,fill=black!8,inner sep=1.1mm},
   every path/.style={line cap=round}]
 \node[orig] (x) at (1.2,0) {\(x\)};
 \node[orig] (y) at (3.8,0) {\(y\)};
 \node[orig] (z) at (2.5,1.8) {\(z\)};
 \node[orig] (xx) at (0,0) {\(x'\)};
 \node[orig] (yy) at (5,0) {\(y'\)};
 \node[orig] (zz) at (3.8,1.8) {\(z'\)};
 \draw[->,>=latex] (x)--(y);
 \draw[->,>=latex] (y)--(z);
 \draw[->,>=latex] (z)--(x);
 \draw[dashed] (x)--(xx) (y)--(yy) (z)--(zz);
 \node at (2.5,-.75) {(a) Product and copies};
 \begin{scope}[xshift=7.1cm]
 \node[orig] (R1) at (0,1.8) {\(R_1\)};
 \node[aux] (d1) at (1.4,0) {\(D_1\)};
 \node[aux] (d2) at (2.8,1.8) {\(D_2\)};
 \node[aux] (d3) at (4.2,0) {\(D_3\)};
 \node[aux] (d4) at (5.6,1.8) {\(D_4\)};
 \node[orig] (R2) at (7,0) {\(R_2\)};
 \draw (R1)--(d1) (R1)--(d2) (d1)--(d2) (d2)--(d3) (d1)--(d3)
 (d2)--(d4) (d3)--(d4) (d3)--(R2) (d4)--(R2);
 \node at (3.5,-.75) {(b) Two rows attached to the auxiliary chain};
 \end{scope}
\end{tikzpicture}
\caption{Two parts of the graph. Each vertex represents a row of three labels, each edge a new center. The dashed edges copy values. Each triangle prescribes one collinear triple of centers. In (b) the four triangles share edges successively, forcing a single intersection of the six rows.}
\label{fig:rows}
\end{figure}

\hd{The matroid} Declare exactly the rows, the matches with their centers, and the center triples just specified to be dependent triples. No pair of labels occurs in two such triples. For two centers this follows since two edges determine at most one triangle. For a center and a mark it follows from injectivity of the matching on that edge. Completing the list of lines by all remaining pairs gives a simple rank-three matroid. Equivalently its bases are the remaining triples. The graph degree is at most five, so a mark belongs to at most six three-point lines, including its row. An auxiliary edge lies in at most two consecutive auxiliary triangles and at most one triangle with an \(R_k\). Its center therefore lies on at most five three-point lines. The other centers lie on three. The number \(m\) of labels is \(O(s)\).

\subsection{Reading a representation over any field}
First take one of the triangles involving auxiliary rows. Its three centers span a line containing none of the marks. Choose a linear form vanishing on that line and normalize the vectors \(p_i,q_i\) representing \(O_i,I_i\) to have value one under the form, and similarly for \(j,k\). Each center is represented by both \(p_i-p_j\) and \(q_i-q_j\), up to scale. Hence
\[
                  q_i-q_j=\lambda_{ij}(p_i-p_j).
\]
The three \(O\)-marks are independent. Summing around the triangle shows that the three scalars have a common value \(\lambda\). The same nonzero vector \(q_i-\lambda p_i\) therefore represents a point on all three rows.

Consecutive auxiliary triangles share two distinct rows, as does each attached triangle with the auxiliary chain when \(r\ge2\). Thus all rows contain a common point \(H\). For \(r=1\) the one attached triangle suffices. The point \(H\) cannot be a label, since the rows have disjoint sets of three labels and no row can contain a fourth.

Fix a representative \(h\) of \(H\) and uniquely normalize the marks on row \(i\) as
\[
           [v_i],\qquad [v_i+h],\qquad [v_i+a_i h].
\]
Here \(a_i\in K^\circ\). For two rows \(h,v_i,v_j\) are independent. Projection between the rows fixes their common point and acts affinely in these coordinates. Indeed the center for \(z\mapsto\alpha z+\beta\) is
\begin{equation}\label{eq:center136}
                  [\alpha v_i-v_j-\beta h],\qquad\alpha\ne0.
\end{equation}
This follows by subtracting the target vector from \(\alpha\) times the source vector. Two matched pairs determine the center. The three matches in each row of the table now force the stated unary relation.

For a product triangle with cyclic indices \(1,2,3\), the centers are represented by
\[
                  a_2v_1-v_2,\qquad a_3v_2-v_3,\qquad a_1v_3-v_1 .
\]
The vectors \(v_1,v_2,v_3\) form a basis because their three labels are independent. The determinant in this basis is \(a_1a_2a_3-1\). Thus the prescribed collinearity forces the product relation, also in characteristic two.

\subsection{Lifting a solution without extra collinearities}
\begin{proof}[Proof of Proposition~\ref{thm:rows136}]
The preceding decoding proves the forward implication. Choose
\begin{equation}\label{eq:bound}
          L=\max\left\{9n,\,7,\,8\binom{m-1}{2}\right\}.
\end{equation}
For \(|K|>L\), lift a solution by Lemma~\ref{lem:shift} and assign its values to the corresponding rows. Choose auxiliary values greedily, avoiding \(0,1\) and the values of already assigned neighbors. There are at most seven exclusions at a step. No auxiliary edge gains a third match. On a product edge \(i\to j\) the image of \(a_i\) is \(a_i a_j=1/a_k\), distinct from \(0,1,a_j\). The last inequality uses \(a_i\ne1\).

Start with independent vectors \(h,e_i\), one \(e_i\) per row. Use the three vectors \(e_i+zh\) for \(z=0,1,a_i\), and the centers in \eqref{eq:center136} with \(e_i\) in place of \(v_i\). Auxiliary centers are differences \(e_i-e_j\). Product centers satisfy the determinant identity above. Thus every prescribed triple is dependent.

To exclude other dependencies, reduce modulo \(h\). A mark has support on one vertex and a center on the two endpoints of its edge. Three marks are independent unless on one row, since two distinct marks on the same row span \(h,e_i\). A center cannot lie on a row. With two marks on different rows, dependence requires the endpoints of its edge and then exactly an affine match. The centers on any forest are independent modulo \(h\) by successive removal of leaves. Moreover a nonzero combination of two centers has at least two vertices in its support, using the leaves of the edges with nonzero coefficients. This treats two centers and a mark. Three edges form a forest unless they are a triangle, and every triangle was accounted for.

Finally map \(h\) to a fixed nonzero vector of \(K^3\) and each \(e_i\) to a variable vector \(v_i\). For each independent triple its determinant is a nonzero polynomial, since a linear map can send the span isomorphically to \(K^3\) with the prescribed image of \(h\). By alternation, terms using the same vector twice vanish, so each determinant has degree at most one in each vector \(v_i\). Only the three marks and at most five incident centers involve \(v_i\). The product over the independent triples therefore has degree at most \(8\binom{m-1}{2}\) in each scalar coordinate. Successive univariate interpolation gives a specialization with nonzero product. Every pair lies in some independent triple, so the projected labels remain distinct projective points. This proves the lift and the quadratic bound.
\end{proof}

\section{A short test for field size}\label{sec:cutoff}

Proposition~\ref{thm:rows136} leaves a finite interval of possible exceptions. We need an existential test for \(|K|>b\) of size \(o(\sqrt b)\), so that adding it to the original system will not make this interval grow past \(b\). We first reduce the problem to a polynomial construction.

\begin{lemma}[Simultaneous vanishing]\label{lem:vanish}
For each integer \(b\ge1\) there exists \(R_b\in\Z[Z]\) such that
\begin{enumerate}
 \item \(R_b\) vanishes as a function on every finite field of size at most \(b\),
 \item \(R_b\) is a nonzero formal polynomial over \(\Q\) and modulo every prime \(p>b\),
 \item \(R_b\) has a division-free circuit over \(0,1\) of size \(b^{o(1)}\).
\end{enumerate}
\end{lemma}

We prove the lemma in Section~\ref{sec:jac}. Here \(b^{o(1)}\) means a bound of \(O_\epsilon(b^\epsilon)\) for every \(\epsilon>0\) as \(b\to\infty\). The distinction between a polynomial and its values is essential. For example \(Z^q-Z\) is nonzero but vanishes on \(\F_q\). The degree in the lemma may be much larger than \(b\).

\begin{proposition}\label{prop:size}
There is an existential arithmetic system over \(0,1\) of size \(b^{o(1)}\) expressing \(|K|>b\) on all fields.
\end{proposition}
\begin{proof}
Let \(S\) be the number of gates in a circuit from Lemma~\ref{lem:vanish} and put \(D=2^S+b\). In particular \(\deg R_b\le D\), by successive doubling. Take the disjunction of the following tests.

\hd{Polynomial} Require \(R_b(z)\ne0\) for some \(z\in K\).

\hd{Characteristic} Guess the bits of a prime \(p\le D\), verify its primality by a Pratt certificate \cite{Pratt135}, and require \(p\cdot1_K=0\). If \(p>b\) this suffices. If \(p\le b\), require one \(x\in K\) such that
\begin{equation}\label{eq:field}
            x^{p^j}\ne x\qquad(1\le j,\ p^j\le b).
\end{equation}
All binary operations here can be implemented over every field. Impose \(z^2=z\) on each bit, and use \(1-z\) and \(zw\) for negation and conjunction. Compute the image of the integer in \(K\) by doubling and addition. Primality, with the certificate as extra input, uses a Boolean circuit of size polynomial in the bit length. For \eqref{eq:field} compute successive \(p\)-th powers by repeated squaring and bit selection. Use at most \(\lfloor\log_2 b\rfloor\) stages, comparing the integer powers to \(b\) in binary with overflow recorded. Inactive tests impose no condition. The total size is polynomial in \(S+\log(b+1)\), hence \(b^{o(1)}\).

If \(|K|\le b\), the polynomial test fails and the characteristic test includes the Frobenius identity on \(K\). For larger fields the polynomial test suffices in characteristic zero or characteristic \(p>D\). When \(p\le D\), use the characteristic test. If necessary, a generator over the prime field in the finite case, or an element outside the finitely many root sets in the infinite case, satisfies \eqref{eq:field}. Finitely many small values of \(b\) may be handled by requiring \(b+1\) distinct elements.
\end{proof}

\subsection{How to obtain simultaneous vanishing}
A polynomial vanishing on all these fields can of course be written down by multiplying many Frobenius differences. The issue is its circuit size. We use the connection between smooth group orders and short arithmetic computations, as in the work of Cheng \cite{Cheng136} on factorial multiples and of Lenstra, Pila and Pomerance \cite{LPP136b} on genus-two curves. We need a single polynomial which is formally nonzero even after reduction at every larger prime.

For odd \(q\) and a squarefree sextic \(f\in\F_q[X]\) of degree six let \(J_f\) denote the Jacobian of the smooth projective curve \(C_f:Y^2=f(X)\). The letter \(f\) here is unrelated to the fixed cubic in Section~\ref{sec:curve}. Put
\[
                 Y(b)=\exp((\log b)^{3/4}) .
\]
An integer is \(y\)-smooth if all its prime divisors are at most \(y\).

\begin{lemma}\label{lem:smooth}
For odd prime powers \(q\to\infty\), at least \(q^{7-o(1)}\) squarefree sextics of degree six over \(\F_q\) have \(Y(q)\)-smooth order \(\#J_f(\F_q)\).
\end{lemma}
\begin{proof}
Put \(x=q^2\) and \(H=q^{3/2}/9\). For large \(q\) we have \(x^{3/5}\le H\le x\). Theorem~1.3 of Lenstra, Pila and Pomerance \cite{LPP1} gives at least
\[
             H\exp\big(-(\log x)^{1/3}(\log\log x)^{8/3}\big)
                    =q^{3/2-o(1)}
\]
integers in \([x,x+H]\) with prime factors at most
\(\exp(c_1(\log x)^{2/3}(\log\log x)^{1/3})\) for a fixed \(c_1\).
This last bound is at most \(Y(q)\) for all sufficiently large \(q\).

By \cite[Theorem~1.2]{LPP136b}, all but at most \(28\sqrt q\) integers in the interval occur as orders for at least
\[
                 \frac{q^{11/2}}{48000(\log q)^2(\log\log q)^2}
\]
squarefree sextics each. The quoted result applies to odd prime powers \(q\ge14{,}400\), and \(28\sqrt q\) is negligible here. Summing over the distinct orders proves the assertion.
\end{proof}

\section{A polynomial from a Jacobian calculation}\label{sec:jac}

We construct a polynomial whose nonvanishing certifies that a multiple of a divisor class is nonzero. There is no need to recognize every such nonzero multiple. The one-sided implication lets us multiply all the nonvanishing checks of a rational calculation together.

\subsection{An open chart and binary multiplication}
Fix a squarefree sextic \(f\) of degree six in characteristic different from two. Write \(\iota\) for the involution of \(C_f\) and \(H\) for its degree-two fiber at infinity. This is a canonical divisor. The chart consists of classes \([D-H]\) with \(D=P+Q\) a pair of finite nonbranch points of distinct abscissas, unordered over the algebraic closure. Use coordinates
\[
 u=(X-x(P))(X-x(Q)),\qquad Y=v(X)\pmod u,\qquad \deg v<2 .
\]
By Riemann--Roch a degree-two class has a unique effective representative unless it is canonical, when its representatives are the fibers of the double cover. Thus the chart is dense and excludes zero.

\begin{lemma}\label{lem:jac}
For \(m\ge2\) use nine parameters
\[
               a_2,\ldots,a_6,\quad x_1,x_2,\quad y_1,y_2 .
\]
For \(x_1\ne x_2\), solve \(f(x_j)=y_j^2\) for \(a_0,a_1\) in \(f=\sum_{i=0}^6 a_i X^i\), and put \(D=(x_1,y_1)+(x_2,y_2)\). An input is valid if \(x_1\ne x_2\), \(y_1y_2a_6\ne0\) and \(f\) is squarefree. There is an integral polynomial \(G_m\) in the nine parameters with a division-free arithmetic circuit of size \(O(1+\log m)\) with the following properties.
\begin{enumerate}
\item on valid inputs in odd characteristic, \([m][D-H]=0\) implies \(G_m=0\),
\item \(G_m\) is a nonzero polynomial in characteristic zero and in every odd characteristic.
\end{enumerate}
\end{lemma}
\begin{proof}
First check that \(2,a_6,x_1-x_2,y_1y_2,\operatorname{disc}(f)\) are nonzero. Interpolate the initial \(u,v\). Use left-to-right binary multiplication starting with the leading one. Each step doubles the current class or adds the original class to a multiple of index at least two.

\hd{A single step} Write \(D_1,D_2\) for the two input divisors, with associated pairs \(u_i,v_i\). For an addition step require \(\gcd(u_1,u_2)=1\) and use the Chinese remainder theorem to compute \(w\equiv-v_i\bmod u_i\). This check follows the prescribed operation even when a specialization makes the two classes equal. For doubling put \(u_1=u_2=u,\ v_1=v_2=v\) and lift \(-v\) to a square root \(w\) of \(f\) modulo \(u^2\). This uses only the inverse of \(-2v\) modulo \(u\). Write \(w=-v+u z\) and solve
\((-2v)z\equiv(f-v^2)/u\bmod u\). In both cases \(w\) describes \(\iota D_1+\iota D_2\) over the monic quartic \(U=u_1u_2\). At nonbranch points \(X\) is a local coordinate, including for the multiplicity-two condition.

Choose \(w\) of degree at most three and put
\[
                   g=Y-w(X),\qquad b_0=(w^2-f)/U .
\]
The division is exact by construction. Require \(\deg b_0=2\), normalize \(b_0\) to a monic \(u'\), and require that \(u'\) be separable and coprime to \(f\). Return \((u',w\bmod u')\).

Indeed \(g\) has poles bounded by \(3H\) and vanishes along \(\iota D_1+\iota D_2\). The residual divisor
\[
         D'=\operatorname{div}(g)+3H-\iota D_1-\iota D_2
\]
is effective of degree two. At the two geometric points at infinity \(Y/X^3\) takes limiting values \(\pm\sqrt{a_6}\). Thus \(\deg(w^2-f)=6\) exactly when neither point is residual. On the affine part the norm of \(g\) to the \(X\)-line is \(w^2-f\). Removing \(U\) subtracts the prescribed zeros with multiplicity. The remaining abscissas are the roots of \(u'\), and their ordinates are given by \(w\).

Since \(D_i+\iota D_i\sim 2H\),
\[
             [D'-H]=[D_1-H]+[D_2-H].
\]
If all checks succeed, the final answer belongs to the chart, hence is nonzero.

\hd{Why the checks hold generically} Work over an algebraically closed field of characteristic different from two and fix any smooth sextic of degree six. Let \(P,Q\) be independent generic points on the curve and write \(\xi=[P+Q-H]\). Then \(\xi\) is generic on \(J_f\), as is \([n]\xi\) for every positive integer \(n\) because multiplication is finite and surjective \cite{MilneAbelian}. This holds even when the characteristic divides \(n\).

For addition to the original class we need disjoint abscissas between the representatives of \([n]\xi\) and \(\xi\), \(n\ge2\). Choose a Weierstrass point \(W\), and put \(j(P)=[P-W]\), so \(j(\iota P)=-j(P)\). A shared abscissa at \(P\) would imply
\[
               [n\pm1]j(P)+[n]j(Q)\in j(C_f).
\]
For either sign the map on the left is dominant. Indeed \(j(C_f)+j(C_f)=J_f\) by Riemann--Roch \cite{MilneJac133}. Applying multiplication by any positive integer shows that each of the two curves being added contains zero and generates \(J_f\). If their sum had dimension one, all translates of the first by points of the second would coincide. Its stabilizer would then contain the entire Jacobian, which is impossible. The same argument applies at \(Q\).

At each step the residual divisor class is generic in degree two, so it has a unique effective representative, lying in the chart. The divisor \(D'\) just constructed is that representative. It has two distinct finite nonbranch abscissas. Thus the degree, separability and coprimality checks all succeed. This proves generic success. The nine parameters realize these generic data by interpolation.

\hd{A single polynomial} Use resultants for coprimality and fixed-size linear algebra with determinant denominators for inverses modulo monic polynomials. Each step has bounded cost. Represent every rational gate by a numerator and denominator without canceling common factors. For an inversion require the numerator being inverted to be nonzero. Take the product of all denominators and the numerators of every required nonvanishing check. Sharing gate outputs keeps the circuit size linear in the number of binary steps. A nonzero product certifies success, and the generic argument proves formal nonvanishing. This gives \(G_m\).
\end{proof}

\begin{example}\label{ex:jac}
Over \(\F_{11}\) take \(f=2X^6+6X^5+2X^4+5X^3+9X^2+8X+4\) and \(D=(0,2)+(1,5)\). For \(\xi=[D-H]\), the first doubling gives \(u'=X^2+3X+9,\ v'=6\). Adding \(\xi\) gives \(X^2+5X+1,\ 5X+5\). Two more doublings give \(X^2+4X+6,\ 6X+10\) for \(12\xi\).
Counting points gives \(14\) over \(\F_{11}\) and \(138\) over \(\F_{121}\). Thus \(\#J_f(\F_{11})=(14^2+138)/2-11=156\), since the symmetric square has one point per class except for the canonical pencil. The binary calculation for \(156\xi\) already stops at \(4\xi\). At that doubling, \(b_0=-(X+1)(X+3)\) and \(f(-3)=0\). The residual divisor has distinct abscissas, so \(4\xi\ne0\), but the branch point puts it outside the chart. This illustrates why the implication in Lemma~\ref{lem:jac}\textup{(i)} goes only one way.
\end{example}

\subsection{Covering the elements of all small fields}
\begin{proof}[Proof of Lemma~\ref{lem:vanish}]
For any bounded set of small \(b\), the product of all \(Z^q-Z\) over prime powers \(q\le b\) suffices. Assume henceforth that \(b\) is sufficiently large. Put \(y=Y(b)\) and
\[
       m=\prod_{\ell\le y,\ \ell\ {\rm prime}}
                     \ell^{\lfloor\log_\ell(16 b^2)\rfloor}.
\]
The Weil bound \(\#J_f(\F_q)\le(\sqrt q+1)^4\) shows that every \(y\)-smooth order for \(q\le b\) divides \(m\). Also \(\log m=O(y\log b)=b^{o(1)}\). Let an integer \(S=b^{o(1)}\) bound the circuit size of \(G_m\), and let \(D_0=2^S\) be an upper bound for its degree.

A uniform tuple in \(\F_q^9\), for odd \(q\le b\) sufficiently large, is a zero of \(G_m\) with probability at least \(q^{-o(1)}\), with the error depending only on \(q\). Indeed for each of the \(q^{7-o(1)}\) sextics of Lemma~\ref{lem:smooth}, the curve bound \(\#C_f(\F_q)\ge q+1-4\sqrt q\) gives \(\gg q^2\) ordered pairs of finite nonbranch points with distinct abscissas. These choices give distinct parameter tuples since the sextic is recovered from the tuple. Their classes are all killed by \(m\).

Let \(h=1+\lceil\log_2 b\rceil\). In one trial substitute for the nine variables the polynomials
\begin{equation}\label{eq:sub}
 T_j(Z)=Z^{h(D_0+1)^{j-1}}+\sum_{k=0}^{h-1}c_{jk}Z^k,
                  \qquad 1\le j\le9 ,
\end{equation}
where the \(c_{jk}\) are independent uniform integers in \(\{0,\ldots,b^5-1\}\). In characteristic zero and every odd characteristic, the substitution preserves formal nonvanishing for \emph{every} draw. The highest degrees of distinct surviving monomials differ by uniqueness of base-\((D_0+1)\) expansion. The largest of them cannot cancel.

Fix an element \(z\) of a field of size at most \(b\) and characteristic \(p>\log b\). Write \(\F_q=\F_p(z)\), possibly a proper subfield. The evaluation of polynomials of degree less than \(h\) at \(z\) maps \(\F_p^h\) onto \(\F_q\). Uniform residue coefficients would therefore give a uniform tuple, regardless of the leading powers. The total variation error from the stated integer sampling is at most \(9hp/b^5=O(h/b^4)\), by counting representatives of each residue. The probability of hitting a zero at \(z\) is consequently at least \(\eta_b=b^{-o(1)}\), uniformly for these \(z\). Indeed for every fixed \(\epsilon\in(0,1)\) the uniform success probability before sampling error is at least \(q^{-\epsilon}\ge b^{-\epsilon}\) for large \(b\), since \(q>\log b\). The error is \(o(b^{-\epsilon})\).

Use \(R=\lceil4\log b/\eta_b\rceil\) independent trials. Multiply the resulting univariate polynomials and multiply once more by the product of the primes at most \(\log b\). This scalar handles all omitted characteristics. Any one element is missed with probability at most \(b^{-4}\). Taking one field of each prime-power size at most \(b\) gives at most \(b^2\) elements altogether. A successful choice thus exists.

The scalar preserves formal nonvanishing modulo primes greater than \(b\). The exponents in \eqref{eq:sub} have bit length \(O(S+\log h)\), the coefficients use \(O(\log b)\) bits, and \(R=b^{o(1)}\). Repeated squaring and binary construction of constants give the required circuit size.
\end{proof}

\section{Computing a common cutoff}\label{sec:last}
The preceding argument establishes existence by sampling. We finish by giving a deterministic search with a finite test at each step. No numerical values for the constants in the asymptotic estimates are needed.

\begin{proof}[Proof of Proposition~\ref{prop:transfer}]
Try \(b=s^2,s^2+1,\ldots\) in order. For a given \(b\), enumerate division-free circuits in one variable over \(0,1\) by increasing gate count. Stop at the first circuit whose polynomial \(R\) satisfies parts \textup{(i)} and \textup{(ii)} of Lemma~\ref{lem:vanish}. Both conditions are decidable. For each prime power \(q=p^a\le b\), reduce \(R\) modulo \(p\) and test divisibility by \(Z^q-Z\). For the second condition check that \(R\ne0\) over \(\Z\) and that its coefficient gcd has no prime factor greater than \(b\), by removing all powers of the primes up to \(b\).

This search terminates for every \(b\), since the product of \(Z^q-Z\) over those prime powers is a monic candidate, with the empty product allowed. By minimality and Lemma~\ref{lem:vanish}, the selected circuit has \(b^{o(1)}\) gates. Build the size test of Proposition~\ref{prop:size} from this circuit and conjoin it to each input. Perform the construction of Proposition~\ref{thm:rows136} for each augmented system. Accept \(b\) and these matroids if all computed bounds \eqref{eq:bound} are at most \(b\). Otherwise try the next integer.

To see termination, let \(t(b)=b^{o(1)}\) bound the additional size of the test. Each lifting bound is at most \(C(s+t(b))^2\) for an absolute \(C\). Since \(t(b)=o(\sqrt b)\), for a sufficiently large absolute \(A\) and \(b=\lceil As^2\rceil\) we have
\[
           \frac{\sqrt C\,s}{\sqrt b}\le\tfrac12,\qquad
           \frac{\sqrt C\,t(b)}{\sqrt b}\le\tfrac12 .
\]
Thus the first accepted \(b\) is \(O(s^2)\) and every output has \(O(s)\) elements. The common test rules out representations for \(|K|\le b\). Above \(b\) the test holds and every solution lifts. This proves \eqref{eq:transfer}.
\end{proof}

The finite tests above certify a transfer from equations to matroids without enumerating proofs in the theory of fields. Given two arbitrary matroids, deciding whether their predicates agree remains a different task. Even on the pairs of Theorem~\ref{thm:main}, where a single test field suffices, representability over that field is already c.e.-complete.

\Needspace{15\baselineskip}
\section*{Funding}
This work was supported by the National Natural Science Foundation of
China (grant number 12571003).

\section*{AI use declaration}
During the preparation and revision of this manuscript,
generative AI tools were used to assist with literature searches,
comparisons with related work, the development and refinement
of mathematical proof strategies and arguments, construction
of examples, and revision of the exposition.
The author has independently reviewed and verified the
mathematical statements, proofs, and references, and assumes
full responsibility for the content of the manuscript.


\end{document}